\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.25in,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage[shortlabels]{enumitem}
\setlist[enumerate,1]{label=\textup{(\alph*)},ref=\textup{(\alph*)}}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=green!40!black,urlcolor=blue!45!black,bookmarksnumbered=true,pdfusetitle]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Vd}{V_{\mathrm{dip}}}
\DeclareMathOperator{\tr}{tr}

\title[Stability for the four-dimensional PPW eigenvalue-sum inequality]{The four-dimensional Payne--P\'olya--Weinberger eigenvalue-sum inequality: a Barta-witness proof, quantitative stability, and sharpness}
\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}
\date{\today}

\begin{document}
\begin{abstract}
For bounded open sets $\Omega\subset\R^4$ the generalized Payne--P\'olya--Weinberger inequality $(\lambda_2+\lambda_3+\lambda_4+\lambda_5)/\lambda_1\le4j_{2,1}^2/j_{1,1}^2$ was recently proved for connected domains by Chen and Yang. We give an independent proof in the style of Tanaka's two- and three-dimensional Barta-witness method. It needs no connectedness or regularity hypotheses and characterizes equality for arbitrary open sets. Its certified positive margins make the argument quantitative. With explicit constants, the deficit $\delta$ controls the quadratic dispersion of $\lambda_2,\dots,\lambda_5$, the distance of the ground state to a ball eigenfunction at order $\delta^{1/2}$, and, under a spectral gap above $\lambda_5$ or for convex $\Omega$, the distance of the span of $u_2,\dots,u_5$ to the ball's dipole space. For convex domains with small deficit it also controls Hausdorff and Fraenkel asymmetry at order $\delta^{2/9}$. Ellipsoids show that the exponent $\tfrac12$ is sharp, and dumbbells and cylinders show that the spectral-gap and threshold hypotheses cannot be dropped.
\end{abstract}
\maketitle

\section{Introduction}

Let $\Omega\subset\R^d$ be a nonempty bounded open set and let $0<\lambda_1(\Omega)\le\lambda_2(\Omega)\le\cdots$ be the eigenvalues of the Dirichlet Laplacian, the Friedrichs extension of $-\Delta$ on $H^1_0(\Omega)$, counted with multiplicity. Payne, P\'olya and Weinberger~\cite{PPW56} conjectured that the disk maximizes $\lambda_2/\lambda_1$ and $(\lambda_2+\lambda_3)/\lambda_1$ among plane domains. Ashbaugh and Benguria proved the single-ratio conjecture in every dimension~\cite{AB92a,AB92b}. They recorded the $d$-dimensional sum version in~\cite[p.~1647]{AB93a}, and Ashbaugh formulated it in~\cite[Problem~1]{Ash99}:
\begin{equation}\label{eq:ppw-d}
\frac{\lambda_2(\Omega)+\cdots+\lambda_{d+1}(\Omega)}{\lambda_1(\Omega)}\;\le\; d\,\frac{j_{d/2,1}^2}{j_{d/2-1,1}^2}.
\end{equation}
Here $j_{\alpha,1}$ is the first positive zero of the Bessel function $J_\alpha$.

Tanaka~\cite[Theorems~1.1--1.2]{Tan26} proved \eqref{eq:ppw-d} for $d=2,3$ on arbitrary bounded open sets. His method combines a spectrahedral Brouwer centring with piecewise-smooth Barta witnesses verified by interval arithmetic. Shortly afterwards Chen and Yang~\cite[Theorem~1.1]{CY26} proved \eqref{eq:ppw-d} for connected domains in every dimension $2\le d\le10$. Their method is analytic, based on spectral splitting and the Borsuk--Ulam theorem. They also showed that equality holds if and only if $\Omega$ agrees with a ball up to a set of zero $H^1$-capacity.

This paper treats $d=4$ by Tanaka's method. Our first theorem re-proves the inequality and its equality case. For connected $\Omega$ this is the case $d=4$ of~\cite[Theorem~1.1]{CY26}; our proof is independent of that work and also characterizes equality for disconnected $\Omega$. The Barta-witness proof has certified positive margins away from isotropy, and they turn the inequality into explicit quantitative stability statements (Theorems~\ref{thm:stab}--\ref{thm:convex}). At $\delta=0$ the partial-sum bounds \eqref{eq:kterm} are~\cite[Corollary~4.2]{CY26} for connected $\Omega$, and their reciprocal-gap half with $k=4$ is~\cite[Theorem~1.2]{LTZ26}; what is new there is the $\delta$-linear improvement and the absence of connectedness hypotheses.

The closest prior quantitative work is that of Huang, Zhou and Zou~\cite{HZZ26}. They prove sharp stability of the Ashbaugh--Benguria deficit for $\lambda_2/\lambda_1$ on convex domains, with optimal Fraenkel exponent $\frac52$ and Hausdorff exponent $\frac{n+4}2$, answering~\cite[Open problem~7.65]{BDP17} in the negative. They also observe that connectedness alone does not give geometric stability (thin tubes), which parallels our dumbbells. Our results concern a different functional, the sum deficit $\delta$. Theorem~\ref{thm:stab} needs no convexity, it controls eigenfunctions and eigenspaces rather than only shapes, and its constants are explicit. Our convex exponent $\frac29$ in Theorem~\ref{thm:convex} is not claimed to be sharp. Theorem~\ref{thm:sharp} shows that the exponent $\frac12$ is sharp and that the gap and threshold hypotheses cannot be removed.

\subsection{Notation}
Throughout, $\mu:=j_{1,1}=3.8317\ldots$, $\nu:=j_{2,1}=5.1356\ldots$ and $\Lambda:=\nu^2-\mu^2=11.6926\ldots$. For a ball $B_r(p)\subset\R^4$ let
\begin{equation}\label{eq:ballfns}
\phi_{B_r(p)}(x):=\frac{J_1(\mu|x-p|/r)}{\pi rJ_2(\mu)\,|x-p|}\,\mathbf 1_{B_r(p)},\qquad\psi_{B_r(p),k}(x):=\frac{2J_2(\nu|x-p|/r)}{\pi r^2J_3(\nu)\,|x-p|^2}\,(x_k-p_k)\,\mathbf 1_{B_r(p)}
\end{equation}
for $0\le k\le3$. The first is the normalized ground state of $B_r(p)$. The other four form an orthonormal basis of its first excited eigenspace $\Vd(B_r(p))$, the \emph{dipole space}. We write
\[
\delta=\delta(\Omega):=4\frac{\nu^2}{\mu^2}-\sum_{m=2}^5\frac{\lambda_m(\Omega)}{\lambda_1(\Omega)},\qquad\gamma_6(\Omega):=\frac{\lambda_6(\Omega)-\lambda_5(\Omega)}{\lambda_1(\Omega)},\qquad R:=\frac{\mu}{\sqrt{\lambda_1(\Omega)}}.
\]
$E_{2..5}(\Omega)$ is the span of the eigenfunctions $u_2,\dots,u_5$ (well defined when $\gamma_6(\Omega)>0$), and $P_E$ is the orthogonal projection onto a closed subspace $E\subset L^2(\R^4)$.

\subsection{Main results}

\begin{theorem}\label{thm:main}
Let $\Omega\subset\R^4$ be a nonempty bounded open set. Then $\delta(\Omega)\ge0$, i.e.
\begin{equation}\label{eq:main}
\frac{\lambda_2(\Omega)+\lambda_3(\Omega)+\lambda_4(\Omega)+\lambda_5(\Omega)}{\lambda_1(\Omega)}\;\le\;4\,\frac{j_{2,1}^2}{j_{1,1}^2}=7.18557939395\ldots .
\end{equation}
Equality holds if and only if there is a ball $B=B_R(x_0)$ such that
\begin{enumerate}
\item\label{it:eq1} $H^1_0(\Omega\cap B)=H^1_0(B)$;
\item\label{it:eq2} $\Omega\cap\partial B=\emptyset$; and
\item\label{it:eq3} either $\Omega\setminus\overline{B}=\emptyset$, or $\lambda_1(\Omega\setminus\overline B)\ge\nu^2/R^2$.
\end{enumerate}
At equality, $u_1=\phi_B$, and $\Vd(B)$ consists of eigenfunctions of $\Omega$ with eigenvalue $\nu^2/R^2$. It equals $E_{2..5}(\Omega)$ when $\Omega\setminus\overline B=\emptyset$ or $\lambda_1(\Omega\setminus\overline B)>\nu^2/R^2$. A connected $\Omega$ attains equality if and only if $\Omega\subseteq B$ and $H^1_0(\Omega)=H^1_0(B)$. If moreover $\Omega=\operatorname{int}\overline\Omega$, this happens if and only if $\Omega=B$.
\end{theorem}

The proof of Theorem~\ref{thm:main} produces an affine centring map $x\mapsto R^{-1}\Sigma_*(x-x_0)$ with centre $x_0\in\R^4$ (Theorem~\ref{thm:brouwer}). Here $\Sigma_*=S_*^{1/2}$ with $S_*\succ0$, $\tr S_*=4$, and $a\in\R^4$ is the vector of eigenvalues of $S_*$. It also produces four orthonormal dipole trial functions $\psi_k^{\mathrm{tr}}\in H^1_0(\Omega)$, built from $u_1$ in Proposition~\ref{prop:reduction}, which span $\mathcal W_{\mathrm{tr}}$. All the constants below are certified rational or decimal bounds (Section~\ref{sec:stab}).

\begin{theorem}\label{thm:stab}
Let $\Omega\subset\R^4$ be any nonempty bounded open set, and let $\delta=\delta(\Omega)$, $R$, $x_0$, $a$ be as above. Set $B:=B_R(x_0)$ and $c_{\mathrm{mult}}:=1/(9.297\times10^9)$.
\begin{enumerate}
\item\label{st:disp} \emph{Self-improvement.} We have
\begin{equation}\label{eq:disp}
\sum_{m=2}^5\frac{\lambda_m}{\lambda_1}+c_{\mathrm{mult}}\sum_{m=2}^5\Big(\frac{\lambda_m}{\lambda_1}-\frac{\nu^2}{\mu^2}\Big)^2\le4\frac{\nu^2}{\mu^2}.
\end{equation}
For $1\le k\le4$ (the case $\delta=0$ is due to~\cite{CY26,LTZ26}, see above),
\begin{equation}\label{eq:kterm}
\frac1k\sum_{m=2}^{k+1}\frac{\lambda_m}{\lambda_1}\le\frac{\nu^2}{\mu^2}-\frac\delta4,\qquad\sum_{m=2}^{k+1}\frac{\lambda_1}{\lambda_m-\lambda_1}\ge\frac{k\mu^2}{\Lambda}+\frac{k\mu^4}{4\Lambda^2}\,\delta .
\end{equation}
\item\label{st:aniso} \emph{Anisotropy.} $\|S_*-I\|_F^2=\|a-\one\|^2\le5{,}199{,}865\,\delta$, and $\|a-\one\|^2\le29{,}863\,\delta$ if $\delta<\delta_{\mathrm{thr}}:=1.2\times10^{-5}/\mu^2\approx8.17\times10^{-7}$.
\item\label{st:gs} \emph{Ground state.} $\|u_1-\phi_B\|_{L^2}\le5{,}428\,\delta^{1/2}$ and $\lambda_1^{-1/2}\|\nabla(u_1-\phi_B)\|_{L^2}\le44\,\delta^{1/6}$.
\item\label{st:pinch} \emph{Multiplet pinching.} $\max_{2\le m\le5}|\lambda_m/\lambda_1-\nu^2/\mu^2|\le83{,}503\,\delta^{1/2}$.
\item\label{st:vol} \emph{Volume.} $|B\setminus\Omega|/|B|\le578\,\delta^{1/3}$.
\item\label{st:dip} \emph{Excited dipoles.} The $\psi^{\mathrm{tr}}_k$ are orthonormal, orthogonal to $u_1$, lie in the operator domain, and satisfy
\begin{gather}
\Big(\sum_k\|\psi^{\mathrm{tr}}_k-\psi_{B,k}\|_{L^2}^2\Big)^{1/2}\le76{,}765\,\delta^{1/2},\label{eq:dipq}\\
\Big(\frac{1}{\lambda_1}\sum_k\|\nabla(\psi^{\mathrm{tr}}_k-\psi_{B,k})\|_{L^2}^2\Big)^{1/2}\le159\,\delta^{1/6}.\label{eq:dipqH}
\end{gather}
For every cutoff $\Theta>\lambda_5/\lambda_1$, the spectral window $E_{(1,\Theta]}:=\operatorname{span}\{u_j:j\ge2,\ \lambda_j\le\Theta\lambda_1\}$ satisfies
\begin{equation}\label{eq:window}
\sum_k\|(I-P_{E_{(1,\Theta]}})\psi^{\mathrm{tr}}_k\|_{L^2}^2\le\frac{\delta}{\Theta-\lambda_5/\lambda_1}.
\end{equation}
If $\gamma_6>0$ then
\begin{equation}\label{eq:grass}
\|P_{E_{2..5}(\Omega)}-P_{\Vd(B)}\|_F\le\sqrt2\big(76{,}765+\gamma_6^{-1/2}\big)\delta^{1/2}.
\end{equation}
If moreover $\delta\le\gamma_6/2$, the L\"owdin orthonormalization $\tilde u_2,\dots,\tilde u_5$ of $P_{E_{2..5}}\psi^{\mathrm{tr}}_k$ satisfies
\begin{equation}\label{eq:lowdin}
\Big(\sum_k\|\tilde u_{k+2}-\psi_{B,k}\|_{L^2}^2\Big)^{1/2}\le\Big(76{,}765+\sqrt{2/\gamma_6}\Big)\delta^{1/2}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:convex}
Let $\Omega\subset\R^4$ be a bounded convex open set, with $R,x_0$ as above and $\delta_{\mathrm{conv}}:=7.22\times10^{-14}$.
\begin{enumerate}
\item\label{cv:in} $B_{(1-h)R}(x_0)\subseteq\Omega$ whenever $h:=70\,\delta^{2/9}<1$.
\item\label{cv:haus} If $\delta<\delta_{\mathrm{conv}}$ and $h_{\mathrm{H}}:=63\,\delta^{2/9}$, then $h_{\mathrm{H}}<\frac1{12}$ and
\[
B_{(1-h_{\mathrm{H}})R}(x_0)\subseteq\Omega\subseteq B_{(1+h_{\mathrm{H}})R}(x_0),\qquad\frac{|\Omega\triangle B_R(x_0)|}{|B_R(x_0)|}\le306\,\delta^{2/9},\qquad\gamma_6(\Omega)>\tfrac12 .
\]
\item\label{cv:dip} For every bounded convex $\Omega$, $\|P_{E_{2..5}(\Omega)}-P_{\Vd(B_R(x_0))}\|_F\le10{,}526{,}316\,\delta^{1/2}$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:sharp}
\begin{enumerate}
\item\label{sh:ell} Let $\mathcal O_\varepsilon:=\operatorname{diag}(e^\varepsilon,e^{-\varepsilon},1,1)B_1(0)$. As $\varepsilon\to0^+$ we have $\delta(\mathcal O_\varepsilon)=O(\varepsilon^2)$, while
\[
\max_{2\le m\le5}\Big|\frac{\lambda_m(\mathcal O_\varepsilon)}{\lambda_1(\mathcal O_\varepsilon)}-\frac{\nu^2}{\mu^2}\Big|=\frac{2\nu^2}{3\mu^2}\varepsilon+O(\varepsilon^2)
\]
and, for explicit $c_*,c_{\mathrm{dip},*}>0$,
\[
\inf_{p,r}\|u_{1}(\mathcal O_\varepsilon)-\phi_{B_r(p)}\|_{L^2}\ge c_*\varepsilon,\qquad\inf_{p,r}\|P_{E_{2..5}(\mathcal O_\varepsilon)}-P_{\Vd(B_r(p))}\|_F\ge c_{\mathrm{dip},*}\varepsilon .
\]
Hence the exponent $\frac12$ in Theorem~\ref{thm:stab}\ref{st:gs}, \ref{st:pinch}, \eqref{eq:grass} and Theorem~\ref{thm:convex}\ref{cv:dip} is optimal among smooth strictly convex domains, as is the exponent $2$ in \eqref{eq:disp}.
\item\label{sh:dumb} There are smooth bounded connected $\Omega_n\subset\R^4$ with $\delta(\Omega_n)\to0$ and $\gamma_6(\Omega_n)\to0$, but $\liminf_n\inf_{p,r}\|P_{E_{2..5}(\Omega_n)}-P_{\Vd(B_r(p))}\|_F\ge\sqrt2$.
\item\label{sh:cyl} The convex cylinders $\mathcal C_L:=(-L,L)\times B^{(3)}_{\pi/\mu}(0)$ have $\delta(\mathcal C_L)\to4\Lambda/\mu^2$ as $L\to\infty$, while their Hausdorff distance to every ball of radius $R(\mathcal C_L)$, measured in units of $R(\mathcal C_L)$, tends to infinity.
\end{enumerate}
\end{theorem}

Part~\ref{sh:dumb} shows that \eqref{eq:grass} needs some gap hypothesis. Part~\ref{sh:cyl} shows that a smallness threshold like $\delta_{\mathrm{conv}}$ in Theorem~\ref{thm:convex}\ref{cv:haus} cannot be removed. The constants are far from optimal; what we certify is their existence and their exponents.

\subsection*{Architecture of the proof}
The first ingredient is the Ashbaugh--Benguria trial field $F(y)=\vartheta(|y|^2)\,y$ built from Bessel functions~\cite{AB92a}. We use the test functions $F_k(\sigma Tx-b)\,u_1(x)$ for $\lambda_2,\dots,\lambda_5$. They must be orthogonal to $u_1$; this gives $4$ centring conditions on $b$. They must be mutually orthogonal, which gives $6$ conditions, and have a common norm, which gives $3$ more.

The equal norms matter for two reasons. With a common normalization $M$, every rotation of the frame of test functions stays orthonormal. Proposition~\ref{prop:reduction} uses this freedom to choose the frame so that it avoids $u_2,u_3,u_4$. The same isotropy makes $\int\sum_kc_kF_k^2v^2=0$ for every trace-free $c$, which leaves a free shift parameter $c$ for the witnesses.

Weinberger's convexity argument~\cite{Wei56} fixes $b$. The remaining nine conditions are then enforced by a Brouwer fixed point on the spectrahedron of positive semi\-definite $4\times4$ matrices of trace four (Section~\ref{sec:centering}). After rotating to principal axes, only the eigenvalues $a$ of $TT^\top$ remain. Inequality \eqref{eq:main} then becomes nonnegativity of an energy $\int P_{a,c}v^2$ for the transformed ground state $v$.

A weighted form of Barta's trick~\cite{Bar37} (Theorem~\ref{thm:barta}) converts this into a pointwise inequality for a weight $w$ and a flux $J$ of our choosing. At $a=\one$ the ball eigenfunctions give an exact witness (Proposition~\ref{prop:iso}). Away from $a=\one$ we use a perturbative family and $114$ rational tetrahedra of witnesses, all certified in interval arithmetic (Section~\ref{sec:cover}).

The certified margins $\kappa(a)$ give $\delta\ge4\kappa(a)/\mu^2$, so a small deficit forces near-isotropy, and the Barta square term then controls $v$. A weighted Hardy--Poincar\'e inequality turns this into ground-state stability. Rayleigh--Parseval bookkeeping turns it into the excited-state statements (Section~\ref{sec:stab}), and convexity turns it into geometric statements (Section~\ref{sec:convex}).

\section{Spectral set-up and the Bessel trial field}\label{sec:setup}

\subsection{Components and the ground state}
Every $u\in H^1_0(\Omega)$ is extended by zero, so $H^1_0(\Omega)\subset H^1(\R^4)$, and $u=0$, $\nabla u=0$ a.e.\ on $\R^4\setminus\Omega$. By Rellich's theorem the Dirichlet Laplacian $-\Delta_\Omega$ has compact resolvent. Fix an $L^2$-orthonormal basis of real eigenfunctions $u_1,u_2,\dots$. The eigenfunctions are orthogonal in $H^1_0$ too, and
\begin{equation}\label{eq:rayleigh}
\lambda_m(\Omega)\int_\Omega\eta^2\le\int_\Omega|\nabla\eta|^2\qquad\text{for all }\eta\in H^1_0(\Omega)\text{ with }\eta\perp u_1,\dots,u_{m-1}.
\end{equation}

\begin{lemma}\label{lem:components}
Let $\{U_\alpha\}$ be the connected components of $\Omega$.
\begin{enumerate}
\item\label{it:c1} $H^1_0(\Omega)=\widehat\bigoplus_\alpha H^1_0(U_\alpha)$, orthogonally in $L^2$ and $H^1$. More generally, if $\Omega=\Omega'\sqcup\Omega''$ with both parts open, then $H^1_0(\Omega)=H^1_0(\Omega')\oplus H^1_0(\Omega'')$, and the spectrum of $\Omega$ is the union, with multiplicity, of the two spectra.
\item\label{it:c2} There are a component $U_*$ with $\lambda_1(U_*)=\lambda_1(\Omega)$ and a first eigenfunction $u_1\in H^1_0(U_*)$, $\|u_1\|_{L^2}=1$, that is smooth and strictly positive on $U_*$. We take it as the first basis vector.
\item\label{it:c3} For $\varphi\in C^1(\R^4)\cap W^{1,\infty}(\R^4)$ we have $\varphi u_1\in H^1_0(U_*)$ and
\begin{equation}\label{eq:ims}
\int|\nabla(\varphi u_1)|^2=\lambda_1(\Omega)\int\varphi^2u_1^2+\int|\nabla\varphi|^2u_1^2 .
\end{equation}
If also $\varphi\in W^{2,\infty}$, then $\varphi u_1\in\operatorname{Dom}(-\Delta_\Omega)$ and $-\Delta_\Omega(\varphi u_1)=\lambda_1\varphi u_1-2\nabla\varphi\cdot\nabla u_1-(\Delta\varphi)u_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~\ref{it:c1} holds because each $\chi\in C^\infty_c(\Omega)$ meets only finitely many components. By \ref{it:c1} and the variational characterization, some component $U_*$ has $\lambda_1(U_*)=\lambda_1(\Omega)$. The standard positivity of the ground state of a connected open set ($|w|$ is again a minimizer, and the strong maximum principle applies) then gives \ref{it:c2}.

For \ref{it:c3}: approximate $u_1$ by $\chi_n\in C^\infty_c(U_*)$. Integrating $|\nabla(\varphi\chi_n)|^2-\nabla\chi_n\cdot\nabla(\varphi^2\chi_n)=|\nabla\varphi|^2\chi_n^2$ and testing the eigenvalue equation against $\varphi^2u_1$ gives \eqref{eq:ims}. For the domain statement, test against $\varphi\zeta$ with $\zeta\in C^\infty_c(\Omega)$ and integrate $u_1\nabla\varphi\cdot\nabla\zeta$ by parts. The resulting right-hand side lies in $L^2$.
\end{proof}

\subsection{The trial field}
For $t\ge0$ define the entire functions
\[
A_1(t):=\frac{J_1(\mu\sqrt t)}{\sqrt t},\qquad A_2(t):=\frac{J_2(\mu\sqrt t)}{t},\qquad Y_2(t):=\frac{J_2(\nu\sqrt t)}{t}.
\]
Both $A_1$ and $Y_2$ are positive on $[0,1)$ and have simple zeros at $t=1$. With the normalizing constant
\[
\varpi:=\frac{\nu J_3(\nu)}{\mu J_2(\mu)}>0
\]
we define
\[
\vartheta(t):=\begin{cases}Y_2(t)/(\varpi A_1(t)),&0\le t<1,\\ t^{-1/2},&t\ge1,\end{cases}
\]
and set $F(y):=\vartheta(|y|^2)\,y$ and $g(r):=r\vartheta(r^2)$. This is the four-dimensional Ashbaugh--Benguria field~\cite{AB92a}. On $B_1$ the function $F_k\,A_1(|y|^2)=\varpi^{-1}J_2(\nu|y|)\,y_k/|y|^2$ is a Dirichlet eigenfunction of the unit ball with eigenvalue $\nu^2$. Outside $B_1$, $F=\hat y:=y/|y|$.

\begin{proposition}\label{prop:field}
\begin{enumerate}
\item\label{it:f1} $\vartheta\in C^1([0,\infty))$ is positive, with $\vartheta(1)=1$ and $\vartheta'(1)=-\frac12$, and $\vartheta''$ is bounded on $[0,1)$ and on $(1,\infty)$. Hence $F\in C^1\cap W^{2,\infty}(\R^4;\R^4)$. Certified bounds give
\[
L_F:=\sup_y\|DF(y)\|_{\mathrm{op}}\le1.52807062,\qquad L_{DF}:=\operatorname*{ess\,sup}_y\sup_{|e|=1}\|D^2F(y)[e]\|_F\le3.470513 .
\]
\item\label{it:f2} $g'>0$ on $[0,1)$, with $g(1)=1$ and $g'(1)=0$. Thus $|F|\le1$, with $|F|<1$ on $B_1$ and $|F|=1$ outside $B_1$.
\item\label{it:f3} The potential $\Phi(y):=\frac12\int_0^{|y|^2}\vartheta$ satisfies $\nabla\Phi=F$ and $\Phi(y)\ge|y|-1$. Moreover $D^2\Phi\succ0$ on $B_1$, and $D^2\Phi(y)=|y|^{-1}(I-\hat y\hat y^\top)$ for $|y|>1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $v_0(r):=J_1(\mu r)/r$ and $v_1(r):=J_2(\nu r)/r$, so that $g=v_1/(\varpi v_0)$ on $[0,1)$. Bessel's equation gives $(r^3v_0')'=-\mu^2r^3v_0$ and $(r^3v_1')'=-(\nu^2-3r^{-2})r^3v_1$. Hence the weighted Wronskian $\mathrm{Wr}:=r^3(v_1'v_0-v_1v_0')$ satisfies
\[
\mathrm{Wr}'=r^3(3r^{-2}-\Lambda)v_0v_1 .
\]
It vanishes at $r=0$ and at $r=1$, since $v_0(1)=v_1(1)=0$. Because $\Lambda>3$, $\mathrm{Wr}'$ changes sign once, from $+$ to $-$. So $\mathrm{Wr}>0$ and $g'=\mathrm{Wr}/(\varpi r^3v_0^2)>0$ on $(0,1)$.

L'H\^opital's rule, with $J_m'(j)=-J_{m+1}(j)$ at zeros of $J_m$, gives $g(1^-)=1$. Since $v_0,v_1$ vanish to first order at $1$, we have $\mathrm{Wr}'=O((1-r)^2)$, hence $\mathrm{Wr}=O((1-r)^3)$, while $v_0^2\asymp(1-r)^2$. So $g'(1^-)=0$, and $g'=\vartheta+2r^2\vartheta'$ gives $\vartheta'(1^-)=-\frac12=\vartheta'(1^+)$. On $[0,1]$, $\vartheta$ is a quotient of entire functions with a removable common zero; on $[1,\infty)$, $\vartheta''=\frac34t^{-5/2}$.

The bounds $L_F$ and $L_{DF}$ are obtained from $DF=\vartheta I+2\vartheta'yy^\top$ and from the exact identity
\[
\|D^2F(y)[e]\|_F^2=\alpha^2t\big[(6\vartheta'+4t\vartheta'')^2+12\vartheta'^2\big]+8\beta^2t\vartheta'^2\qquad(e=\alpha\hat y+\beta e^\perp,\ t=|y|^2).
\]
For $t>1$ this equals at most $3/t^2$. On $[0,1]$ it is enclosed on $500$ slabs at $60$ digits.

For \ref{it:f3}: $D^2\Phi=DF$ has eigenvalue $\vartheta$ on $y^\perp$ and $g'(|y|)$ along $\hat y$. The function $r\mapsto\Phi(re_1)-(r-1)$ has derivative $g-1\le0$ and is constant for $r\ge1$ with value $\Phi(e_1)>0$.
\end{proof}

\section{Spectrahedral centring and the reduced energy}\label{sec:centering}

Let $\cA:=\{a\in\R^4:0<a_0\le a_1\le a_2\le a_3,\ \sum_ka_k=4\}$, $D_a:=\operatorname{diag}(a_0,\dots,a_3)$ and $\sigma:=R^{-1}=\sqrt{\lambda_1(\Omega)}/\mu$.

\begin{theorem}\label{thm:brouwer}
There are $a\in\cA$, $U\in SO(4)$ and $b\in\R^4$ with the following property. Set $T:=D_a^{1/2}U^\top$ and $\tilde\phi_k(x):=F_k(\sigma Tx-b)$. Then
\begin{equation}\label{eq:centring}
\int_\Omega\tilde\phi_k\,u_1^2=0,\qquad\int_\Omega\tilde\phi_j\tilde\phi_k\,u_1^2=M\,\delta_{jk}\qquad(0\le j,k\le3),
\end{equation}
where $M:=\frac14\int_\Omega|F(\sigma Tx-b)|^2u_1^2\in(0,\frac14]$. Equivalently, with $S_*:=UD_aU^\top$, $\Sigma_*:=S_*^{1/2}=UT$ and $x_0:=RT^{-1}b$, the field $f_*(x):=F(R^{-1}\Sigma_*(x-x_0))$ is centred and has isotropic $u_1^2$-covariance $MI$.
\end{theorem}

\begin{proof}
Let $\mathcal K:=\{S\in\mathrm{Sym}_4(\R):S\succeq0,\ \tr S=4\}$ and $\mathcal K_\varepsilon:=\{S\in\mathcal K:S\succeq\varepsilon I\}$. These are compact convex subsets of the nine-dimensional affine space $\{\tr S=4\}$.

\emph{Centring.} For $S\in\mathcal K_\varepsilon$ let $\cE_S(b):=\int_\Omega\Phi(\sigma S^{1/2}x-b)\,u_1^2$. This is a $C^2$ convex function with $\nabla\cE_S(b)=-\int F(\sigma S^{1/2}x-b)\,u_1^2$. By Proposition~\ref{prop:field}\ref{it:f3}, $\xi^\top D^2\Phi(y)\xi=0$ only for $y\in\R\xi$. Since $u_1>0$ on the open set $U_*$, it follows that $D^2\cE_S\succ0$. Moreover $\nabla\cE_S(b)\cdot b>0$ for $|b|>2\sigma\sup_\Omega|x|$. Hence $\cE_S$ has a unique critical point $b(S)$, which depends continuously on $S$, and the field is centred there.

\emph{Isotropy.} Let $M(S):=\int FF^\top(\sigma S^{1/2}x-b(S))\,u_1^2$ and let $Z(S):=M(S)-\frac14\tr M(S)\,I$ be its trace-free part. Brouwer's theorem for $S\mapsto\Pi_{\mathcal K_\varepsilon}(S-Z(S))$, with $\Pi$ the nearest-point projection in $\{\tr S=4\}$, gives $S_\varepsilon$ such that
\begin{equation}\label{eq:vi}
\langle Z(S_\varepsilon),Y-S_\varepsilon\rangle\ge0\qquad\text{for all }Y\in\mathcal K_\varepsilon .
\end{equation}
Along a subsequence $S_\varepsilon\to S_*\in\mathcal K$ and $b(S_\varepsilon)\to b_0$. The limit field $f_*$ is centred, and \eqref{eq:vi} persists for $Z_*:=Z(S_*)$ and all $Y\in\mathcal K$ (test with $(1-\varepsilon)Y+\varepsilon I$).

\emph{Boundary repulsion.} Suppose $S_*\xi=0$ with $|\xi|=1$. Then $\xi\cdot(\sigma S_*^{1/2}x-b_0)=-\xi\cdot b_0$, so $\xi\cdot f_*=-(\xi\cdot b_0)\vartheta(|\cdot|^2)$. Centring forces $\xi\cdot b_0=0$, hence $\xi^\top M_*\xi=0$. Testing \eqref{eq:vi} with $Y=4\xi\xi^\top$ gives
\[
0\le-\int|S_*^{1/2}f_*|^2u_1^2 .
\]
This is impossible, because $S_*^{1/2}f_*$ vanishes only on a proper affine subspace. So $S_*\succ0$ is relatively interior, and \eqref{eq:vi} forces $Z_*=0$. Diagonalizing $S_*=UD_aU^\top$ and using the equivariance $F(U^\top z)=U^\top F(z)$ gives \eqref{eq:centring}.
\end{proof}

For trace-free $c$, consider $\int\sum_kc_kF_k^2v^2$. By the isotropic covariance in \eqref{eq:centring}, this integral equals $M\sum_kc_k=0$, so adding it to the energy below changes nothing in \eqref{eq:reduction}. The shift $c$ is therefore a free parameter that the witnesses can tune. Near isotropy they take $c\approx\Lambda(a-\one)$. As $a_0\to0$ they push $c_0$ towards $-\Lambda$ (Section~\ref{sec:why}). Accordingly, for $a\in\cA$ and $\sum_kc_k=0$ define the \emph{shifted Barta potential}
\[
P_{a,c}(y):=\Lambda|F(y)|^2-\sum_{k=0}^3a_k\,|\partial_kF(y)|^2+\sum_{k=0}^3c_k\,F_k(y)^2 .
\]

\begin{proposition}\label{prop:reduction}
Let $(a,U,b,M)$ be as in Theorem~\ref{thm:brouwer}, $\Omega_y:=\sigma T\Omega-b$, and $v(y):=(\sigma^4\det T)^{-1/2}u_1\big((\sigma T)^{-1}(y+b)\big)$. Then $v\ge0$, $\|v\|_{L^2}=1$, and
\begin{equation}\label{eq:weak}
\sum_{k=0}^3a_k\int\partial_kv\,\partial_k\varphi=\mu^2\int v\varphi\qquad(\varphi\in H^1_0(\Omega_y)).
\end{equation}
There are orthonormal $\eta_0,\dots,\eta_3\in\operatorname{span}\{\psi_k^{\mathrm{tr}}\}$, where $\psi^{\mathrm{tr}}_k:=M^{-1/2}f_{*,k}u_1$, with $\eta_m\perp u_1,\dots,u_{m+1}$. Their Rayleigh quotients $\rho_m:=\lambda_1^{-1}\|\nabla\eta_m\|^2$ satisfy $\lambda_{m+2}\le\rho_m\lambda_1$ and, for every trace-free $c$,
\begin{equation}\label{eq:parseval}
\sum_{m=0}^3\sum_{j\ge m+2}\frac{\lambda_j-\lambda_{m+2}}{\lambda_1}\langle\eta_m,u_j\rangle^2=\sum_{m=0}^3\Big(\rho_m-\frac{\lambda_{m+2}}{\lambda_1}\Big)=\delta-\frac{1}{\mu^2M}\int P_{a,c}\,v^2 .
\end{equation}
In particular
\begin{equation}\label{eq:reduction}
\delta\;\ge\;\frac{1}{\mu^2M}\int_{\Omega_y}P_{a,c}\,v^2 .
\end{equation}
\end{proposition}

\begin{proof}
Since $TT^\top=D_a$, we have $|\nabla_xG(\sigma Tx-b)|^2=\sigma^2\sum_ja_j(\partial_jG)^2$, which gives \eqref{eq:weak}. By \eqref{eq:centring} the functions $\hat\psi_j:=M^{-1/2}\tilde\phi_ju_1$ are orthonormal and orthogonal to $u_1$, and $\psi^{\mathrm{tr}}_k=\sum_jU_{kj}\hat\psi_j$. By Lemma~\ref{lem:components}\ref{it:c3} they lie in the operator domain.

Let $\Gamma_{rj}:=\langle u_{r+2},\hat\psi_j\rangle$ for $0\le r\le2$. Choose orthonormal $\xi^{(3)},\xi^{(2)},\xi^{(1)},\xi^{(0)}$ successively, with $\xi^{(m)}$ orthogonal to the first $m$ rows of $\Gamma$ and to the vectors already chosen; each step imposes at most three constraints in $\R^4$. Then $\eta_m:=\sum_j\xi^{(m)}_j\hat\psi_j$ is orthogonal to $u_1,\dots,u_{m+1}$. By \eqref{eq:rayleigh} and \eqref{eq:ims},
\[
\lambda_{m+2}\le\rho_m\lambda_1,\qquad\rho_m=1+\frac{1}{\mu^2M}\int\sum_ja_j\big(\partial_j(\xi^{(m)}\cdot F)\big)^2v^2 .
\]
Summing over $m$ uses $\sum_m\xi^{(m)}\xi^{(m)\top}=I$, $\int|F|^2v^2=4M$ and $\int\sum_kc_kF_k^2v^2=0$, and gives $\sum_m\rho_m=4\nu^2/\mu^2-(\mu^2M)^{-1}\int P_{a,c}v^2$. Expanding $\eta_m$ in the eigenbasis gives $\rho_m=\sum_{j\ge m+2}(\lambda_j/\lambda_1)\langle\eta_m,u_j\rangle^2$ and $\sum_j\langle\eta_m,u_j\rangle^2=1$, which yields \eqref{eq:parseval}. Every term on its left is nonnegative.
\end{proof}

\section{The weighted Barta identity}\label{sec:barta}

For $a\in\cA$, a bounded open set $D$, a weight $w>0$ on $D$ and a flux $J=(J_0,\dots,J_3)$, put
\[
\cB_a[w,J]:=\mu^2w+\sum_{k=0}^3\Big(\frac{a_k}{2}\partial_k^2w+\partial_kJ_k+\frac{J_k^2}{a_kw}\Big)\qquad\text{on }D .
\]
This is a weighted ground-state substitution. If $J_k=a_kw\,\partial_k\log\phi$ for some $\phi>0$, the square term of \eqref{eq:barta} below becomes $w\sum_ka_k\phi^2(\partial_k(v/\phi))^2$, which vanishes exactly when $v$ is proportional to $\phi$. The isotropic witness $J^0=w_0\nabla\log\phi_0$ of Proposition~\ref{prop:iso} is of this form. Away from $a=\one$ we use the freedom to choose $w$ and $J$ independently of any single $\phi$.

\begin{theorem}\label{thm:barta}
Let $w\in C^1_c\cap W^{2,\infty}(\R^4)$ and $J\in C_c\cap W^{1,\infty}(\R^4;\R^4)$ be supported in $\overline D$. Assume $w>0$ on $D$, $|\partial D|=0$ and $J_k^2/w\in L^\infty(D)$. Then for every $v\in H^1_0(\Omega_y)$ solving \eqref{eq:weak} and every trace-free $c$,
\begin{equation}\label{eq:barta}
\int P_{a,c}v^2=\int_{\R^4\setminus D}P_{a,c}v^2+\int_Dw\sum_ka_k\Big(\partial_kv-\frac{J_k}{a_kw}v\Big)^2+\int_D\big(P_{a,c}-\cB_a[w,J]\big)v^2 .
\end{equation}
\end{theorem}

\begin{proof}
Test \eqref{eq:weak} with $wv$. This gives $\sum_ka_k\int_D(w(\partial_kv)^2+\partial_kw\,v\partial_kv)=\mu^2\int_Dwv^2$. Integration by parts, $\int\big((\partial_k\eta)v^2+2\eta v\partial_kv\big)=0$, is valid for compactly supported Lipschitz $\eta$ and $v\in H^1(\R^4)$ by density. With $\eta=\frac12\partial_kw$ it gives $\int\partial_kw\,v\partial_kv=-\frac12\int\partial_k^2w\,v^2$, and with $\eta=J_k$ it gives $-2\int J_kv\partial_kv=\int\partial_kJ_k\,v^2$. Expanding the square and inserting these identities shows that the square term equals $\int_D\cB_a[w,J]v^2$.
\end{proof}

We call $(c,D,w,J)$ a \emph{witness for $a$ with margin $\kappa\ge0$} if it satisfies the hypotheses of Theorem~\ref{thm:barta} together with
\begin{equation}
P_{a,c}-\cB_a[w,J]\ge\kappa\ \text{ a.e.\ on }D,\qquad P_{a,c}\ge\kappa\ \text{ on }\R^4\setminus D .
\end{equation}
For such a witness, \eqref{eq:barta} gives $\int P_{a,c}v^2\ge\kappa$. Outside the unit ball, $F=\hat y$ and $|\partial_kF|^2=(1-\hat y_k^2)/|y|^2$, so
\begin{equation}\label{eq:exterior}
P_{a,c}(y)=\sum_{k=0}^3\Big(\Lambda+c_k-\frac{4-a_k}{|y|^2}\Big)\hat y_k^2\qquad(|y|\ge1).
\end{equation}

\section{The isotropic point and the ball}\label{sec:iso}

Let $\phi_0(y):=A_1(|y|^2)$, let $w_0:=(1-|F|^2)_+$, and let $J^0:=w_0\nabla\log\phi_0$ on $B_1$, extended by zero. Write $m(t):=2A_1'(t)/A_1(t)=-\mu A_2(t)/A_1(t)$, so that $\nabla\log\phi_0=m(t)\,y$ with $t=|y|^2$. Note that $(1-t)m(t)\to-2$ as $t\to1^-$.

\begin{proposition}\label{prop:iso}
The quadruple $(0,B_1,w_0,J^0)$ is a witness for $a=\one$. Its slack vanishes identically on $B_1$, i.e.\ $P_{\one,0}-\cB_{\one}[w_0,J^0]\equiv0$ there, and $P_{\one,0}\ge\Lambda-3>8.69$ on $\R^4\setminus B_1$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:field}, $1-g^2$ vanishes to second order at $r=1$ with bounded one-sided second derivatives. Hence $w_0\in C^1_c\cap W^{2,\infty}$, and $J^0=w_0m\,y=O(1-|y|^2)$ is Lipschitz with $|J^0|^2/w_0$ bounded.

On $B_1$ we have $-\Delta\phi_0=\mu^2\phi_0$ and $-\Delta(F_k\phi_0)=\nu^2F_k\phi_0$, hence $\Delta F_k+2\nabla\log\phi_0\cdot\nabla F_k+\Lambda F_k=0$. Combined with $\frac12\Delta|F|^2=F\cdot\Delta F+\sum_k|\partial_kF|^2$, this gives
\[
P_{\one,0}=\tfrac12\Delta w_0+\nabla w_0\cdot\nabla\log\phi_0 .
\]
The identity $\Delta\log\phi_0+|\nabla\log\phi_0|^2=-\mu^2$ shows that $\cB_{\one}[w_0,J^0]$ is the same expression. Outside $B_1$, \eqref{eq:exterior} gives $P_{\one,0}=\Lambda-3/|y|^2$.
\end{proof}

The Dirichlet eigenvalues of $B_R\subset\R^4$ are $j_{\ell+1,k}^2/R^2$ ($\ell\ge0$, $k\ge1$), with multiplicity $(\ell+1)^2$. The zeros $j_{\alpha,k}$ increase in $\alpha$ and in $k$~\cite{Wat44}, and $j_{2,1}<j_{3,1}=6.3801\ldots<j_{1,2}=7.0155\ldots$. Hence
\begin{equation}\label{eq:ball}
\lambda_1(B_R)=\frac{\mu^2}{R^2},\qquad\lambda_2=\dots=\lambda_5=\frac{\nu^2}{R^2},\qquad\lambda_6(B_R)=\frac{j_{3,1}^2}{R^2},
\end{equation}
with ground state and dipole basis \eqref{eq:ballfns}. In particular balls attain equality in \eqref{eq:main}.

By Lommel's integral, the isotropic trial mass is
\[
M_0:=\frac14\int_{B_1}|F|^2\phi_{B_1}^2=\frac{\mu^2}{4\nu^2}.
\]
Moreover $M_0^{-1/2}F_k(R^{-1}(x-x_0))\,\phi_{B_R(x_0)}=\psi_{B_R(x_0),k}$, and $\int|\nabla(\xi\cdot F)|^2\phi_{B_1}^2=\Lambda M_0$ for every unit vector $\xi$.

\section{Witnesses on the whole anisotropy simplex}\label{sec:cover}

\subsection{Why the witnesses take this form}\label{sec:why}
Two obstructions dictate the witness shapes.

\emph{Radial weights with axis-separable fluxes give no margin.} Take a radial weight $w(t)$ on $D=B_1$ and an axis-separable flux $J_k=y_kj_k(t)$. On the diagonal $y_0^2=\dots=y_3^2=t/4$ every $a$- and $c$-dependent term equals its isotropic value, except $\frac t4\sum_kj_k^2/(a_kw)$. By Cauchy--Schwarz and $\sum_ka_k=4$, this term is at least $\frac t4(\sum_kj_k)^2/(4w)$, which is its value for the isotropic pair $(w,\bar J)$ with $\bar J_k:=y_k\cdot\frac14\sum_jj_j$. Hence the slack at $a$ on the diagonal is at most the slack of $(w,\bar J)$ at $a=\one$. That slack is radial, so it is the same everywhere in $B_1$. If it were at least some $\kappa>0$, then $(0,B_1,w,\bar J)$ would be a witness at $a=\one$ with positive margin, and \eqref{eq:reduction} would give $\delta(B)>0$ for balls, which is false. For instance, for $w=w_0$ and $J_k=y_k\big(a_kw_0m(t)+\beta_k(t)\big)$ with $\sum_k\beta_k\equiv0$, the diagonal slack is explicitly $-\frac{t}{4w_0}\sum_k\beta_k^2/a_k\le0$. Since Section~\ref{sec:proof} needs $\kappa(a)>0$ for $a\ne\one$, our witnesses use angle-dependent weights.

\emph{Unit-ball support breaks down near the face $a_0=0$.} At $y=e_0$, \eqref{eq:exterior} forces $c_0\ge4-\Lambda-a_0\approx-7.69$. In the witness search, however, interior cancellation along $e_0$ near $a_0=0$ is feasible only for $c_0$ near $-\Lambda\approx-11.69$; at $a=(0,0.02,1.98,2.00)$ the feasible band found is roughly $[-11.69,-10.56]$. This is a numerical finding, not a theorem. It is why the witnesses for $a_0\le\frac14$ (Regime~IIb below) live on an ellipsoid $E_R\supset\overline{B_1}$ elongated in the $y_0$ direction, where the exterior constraint is relaxed.

\subsection{The parameter simplex and its cover}
The affine bijection
\[
a_0=1-h,\quad a_1=1+\tfrac p3-q-r,\quad a_2=1+\tfrac p3+q-r,\quad a_3=1+\tfrac p3+q+3r,\qquad h:=p+q+r,
\]
maps the tetrahedron $\cT:=\{p,q,r\ge0,\ h\le1\}$, of volume $\frac16$, onto $\overline\cA$. Its part $\{h<1\}$ corresponds to $\cA$, and $h=0$ to $a=\one$. Regime~I is $0<h\le\frac18$, of volume $\frac1{3072}$. Regime~IIa is $\frac18\le h\le\frac34$, covered by $63$ rational tetrahedra of total volume $\frac{215}{3072}$. Regime~IIb is $\frac34\le h\le1$, covered by $51$ rational tetrahedra of total volume $\frac{296}{3072}$.

\begin{proposition}\label{prop:partition}
The $114$ tetrahedra $T_1,\dots,T_{114}$ have pairwise disjoint interiors, and $\cT=\{0\}\cup(\cT\cap\{0<h\le\frac18\})\cup\bigcup_iT_i$.
\end{proposition}

\begin{proof}
The following is checked in exact rational arithmetic. Each $T_i$ lies in the convex body $K:=\cT\cap\{h\ge\frac18\}$: its vertices satisfy $p,q,r\ge0$ and $\frac18\le h\le1$. Every pair with overlapping bounding boxes ($1{,}357$ of the $6{,}441$ pairs) is separated by an explicit rational plane. The volumes sum to $\frac{511}{3072}=\operatorname{vol}K$.

The union is a compact subset of $K$ of full volume. Its complement in $K$ is relatively open, and a nonempty relatively open subset of a convex body with interior has positive volume. So the union is all of $K$.
\end{proof}

\subsection{Witness families}
We write $t:=|y|^2$ and $u:=(y_k^2/t)_k$, which lies in the simplex $\Delta_3$.

\emph{Regime IIa} uses one shape on $D=B_1$:
\begin{equation}\label{eq:shapeB}
w=(1-t)_+^2P_{\mathrm w}(y)+c_{\mathrm w0}\,w_0,\qquad J_k=y_k\big((1-t)_+P_{\mathrm u,k}(y)+c_{\mathrm u0,k}\,w_0m(t)\big)\mathbf 1_{B_1}.
\end{equation}
\emph{Regime IIb} uses an ellipsoid $D=E_R:=\{s(y):=\sum_ky_k^2/R_k^2<1\}$ with $R_k\ge\frac{17}{16}$:
\begin{equation}\label{eq:shapeE}
w=(1-s)_+^3P_{\mathrm w}(\hat e)+c_{\mathrm w0}\,w_0,\qquad J_k=y_k(1-s)_+^2P_{\mathrm u,k}(\hat e)+c_{\mathrm u0,k}\,y_kw_0m(t)\mathbf 1_{B_1},
\end{equation}
where $\hat e_k:=y_k^2/R_k^2$. In both shapes $P_{\mathrm w}$ and $P_{\mathrm u,k}$ are even polynomials with dyadic coefficients.

The weights are nondegenerate at the boundary of $D$. In \eqref{eq:shapeB}, $w/(1-t)^2$ is bounded below by a positive constant on $B_1$. In \eqref{eq:shapeE}, $P_{\mathrm w}$ is bounded below by a positive constant on $E_R\setminus B_1$, and $w>0$ on $B_1$. Since $w_0m(t)\,y$ is Lipschitz and vanishes on $|y|=1$, the hypotheses of Theorem~\ref{thm:barta} hold. The seam $|y|=1$ inside $E_R$ creates no singular terms.

Each tetrahedron $T_i$ carries one weight $w$, shared by its four vertices $a^{(\ell)}$. Each vertex has its own trace-free shift $c^{(\ell)}$ and its own flux $J^{(\ell)}$, with $J^{(\ell)}_k\equiv0$ whenever $a^{(\ell)}_k=0$; such vertices lie on the face $h=1$.

\emph{Regime I is not of polynomial shape.} Write $(p,q,r)=h\theta$ with $\theta$ in the standard $2$-simplex and $0<h\le\frac18$. Then $a_k=1+h\eta_k(\theta)$ with $\sum_k\eta_k=0$. Put $S_2:=\sum_k\eta_k^2\in[\frac43,12]$, so that $\|a-\one\|^2=h^2S_2$.

The shift is quadratic in $h$, with a fixed dyadic constant $\gamma_{\mathrm I}$ stored with the witness data:
\[
c_k=h\Lambda\eta_k+h^2\gamma_{\mathrm I}\big(\eta_k^2-\tfrac14S_2\big).
\]

With $\cQ_\eta(y):=\sum_j\eta_jy_j^2$ and $\mathcal E_2(y):=\sum_j\eta_j^2y_j^2$, the weight and flux are
\begin{align}
w&=w_0+hW_1(t)\,\cQ_\eta+h^2(1-t)^2\big(P_{20}(t)S_2+P_{21}(t)\mathcal E_2+P_{22}(t)\cQ_\eta^2\big),\\
J_k&=a_k\big(w\,m(t)\,y_k+(1-t)\,y_k\,\Upsilon_k\big).\label{eq:regIJ}
\end{align}
Here $W_1=(1-t)^2P_1$, and $P_1,P_{2i}$ are dyadic polynomials in $t$. The profile $\Upsilon_k$ is of order $h$: its $O(h)$ part is $h\big(\frac{f_A}{1-t}\eta_k+\frac{tf_B}{1-t}\hat q\big)$ with $\hat q:=\cQ_\eta/t$, plus $O(h^2)$ dyadic polynomial terms. The functions $f_A,f_B$ are real-analytic profiles built from $\vartheta$, $w_0$ and $m$.

The flux \eqref{eq:regIJ} meets the regularity hypotheses despite the simple pole of $m$ at $t=1$. Indeed $w$ vanishes to second order there and $(1-t)m(t)\to-2$, so $w\,m\,y=O(1-t)$. Moreover $f_A$ and $f_B$ vanish at $t=1$, so $f_A/(1-t)$ and $f_B/(1-t)$ extend analytically to $[0,1]$. Hence $J$ is Lipschitz, vanishes on $|y|=1$, and has $J_k^2/w$ bounded.

By Proposition~\ref{prop:iso} the order-$h^0$ terms of $P_{a,c}-\cB_a$ vanish. The first-order profiles $W_1$, $f_A$, $f_B$ are chosen so that the order-$h$ terms vanish as well. Clearing the positive factor $w_0w/(1-t)^4$ leaves
\begin{equation}\label{eq:regI}
\frac{w_0\,w}{(1-t)^4}\big(P_{a,c}-\cB_a[w,J]\big)=h^2N_{\mathrm I}(h,\theta,u;t),
\end{equation}
where $N_{\mathrm I}$ is an explicit $80$-term combination of analytic radial profiles and polynomials in $(h,\theta,u)$.

\begin{proposition}\label{prop:perspective}
Let $a=\sum_\ell\alpha_\ell a^{(\ell)}\in\cA$ be a convex combination of the vertices of $T_i$. Put $c:=\sum_\ell\alpha_\ell c^{(\ell)}$ and $J_k:=\sum_\ell\alpha_\ell J^{(\ell)}_k$. Then $P_{a,c}=\sum_\ell\alpha_\ell P_{a^{(\ell)},c^{(\ell)}}$, and on $D$
\[
P_{a,c}-\cB_a[w,J]\ge\sum_\ell\alpha_\ell\Big[P_{a^{(\ell)},c^{(\ell)}}-\mu^2w-\sum_{k:\,a^{(\ell)}_k>0}\Big(\frac{a_k^{(\ell)}}2\partial_k^2w+\partial_kJ_k^{(\ell)}+\frac{(J_k^{(\ell)})^2}{a_k^{(\ell)}w}\Big)\Big].
\]
\end{proposition}

\begin{proof}
Everything except the flux-square term is affine in $(a,c,J)$. For that term, Cauchy--Schwarz over the vertices with $a^{(\ell)}_k>0$ gives
\[
J_k^2\le a_k\sum_\ell\alpha_\ell\frac{(J^{(\ell)}_k)^2}{a^{(\ell)}_k},
\]
which is the convexity of $(a_k,J_k)\mapsto J_k^2/a_k$.
\end{proof}

On the exterior of $E_R$, put $\tilde e_k:=(y_k^2/R_k^2)/s$, which lies in the simplex $\Delta_3$. Expanding \eqref{eq:exterior} shows that $P_{a,c}(y)$ is a convex combination, with weights $1-1/s$ and $1/s$, of
\[
\frac{\sum_k(\Lambda+c_k)R_k^2\tilde e_k}{\sum_jR_j^2\tilde e_j}\qquad\text{and}\qquad\frac{\sum_{k,j}G_{kj}\tilde e_k\tilde e_j}{\sum_{k,j}R_k^2R_j^2\tilde e_k\tilde e_j}.
\]
Here $G_{kk}=(\Lambda+c_k)R_k^4-(4-a_k)R_k^2$ and, for $k\ne j$, $2G_{kj}=(2\Lambda+c_k+c_j)R_k^2R_j^2-4(R_k^2+R_j^2)+a_kR_k^2+a_jR_j^2$. Hence
\begin{equation}\label{eq:extE}
P_{a,c}\ge\min\Big(\min_k(\Lambda+c_k),\ \min_{k\le j}\frac{G_{kj}}{R_k^2R_j^2}\Big)\qquad\text{on }\R^4\setminus E_R .
\end{equation}
On $\R^4\setminus B_1$, \eqref{eq:exterior} gives $P_{a,c}\ge\min_k(\Lambda+c_k-4+a_k)$ directly.

We next clear denominators, which reduces each vertex bracket of Proposition~\ref{prop:perspective} to a polynomial inequality.
\begin{itemize}
\item In Regime IIa, multiplying by $w/(1-t)^2$ gives a homogeneous polynomial of degree $7$ in $u\in\Delta_3$. Its coefficients depend on $t$ through the radial Bessel profiles, which we enclose by rigorous Taylor jets on a subdivision of $[0,1]$ into $t$-slabs.
\item In the inner zone $B_1$ of Regime IIb, multiplying by $w$ gives a homogeneous polynomial of degree $12$ in $u$, with $t$-dependent coefficients enclosed in the same way.
\item In the outer zone $E_R\setminus B_1$ the expression is purely polynomial. In seam-adapted coordinates $\tau\in[0,1]$, $\hat u\in\Delta_3$, multiplying by an explicit positive factor gives a polynomial homogeneous of degree $17$ in $\hat u$.
\end{itemize}

\subsection{The certified positivity theorem}

\begin{theorem}\label{thm:cover}
For every $a\in\cA$ there is a witness for $a$ with margin $\kappa(a)$, where:
\begin{enumerate}
\item $\kappa(\one)=0$;
\item $\kappa(a)\ge\kappa_{\mathrm I}\|a-\one\|^2$ with $\kappa_{\mathrm I}\ge1.229132\times10^{-4}$ in Regime~I;
\item $\kappa(a)\ge3\times10^{-6}$ in Regimes IIa and IIb.
\end{enumerate}
\end{theorem}

\begin{proof}
The proof has three layers.

\emph{(A) Hand-proved reductions.} These are Propositions~\ref{prop:partition} and~\ref{prop:perspective}, the exterior bounds \eqref{eq:exterior} and \eqref{eq:extE}, and the regularity of the shapes. By Proposition~\ref{prop:perspective}, vertex margins $\kappa_i$ on $T_i$, together with an exterior bound $\kappa_i$ at the vertices (which is affine in $(a,c)$), give margin $\kappa_i$ on $\cA\cap T_i$.

\emph{(B) Explicit witnesses.} The Regime~I coefficients and, for each tetrahedron, the weight, the vertex shifts and the fluxes are stored as $66{,}273$ integer numerators over $2^{20}$. The $204$ semi-axes $R_k$ of Regime~IIb are stored separately as rationals over $16$. The identities behind \eqref{eq:regI}, the exterior expansion and the cleared Regime~II polynomials are checked symbolically over $\mathbb Q$.

\emph{(C) Machine certificates.} We use interval arithmetic in Arb~\cite{Joh17} at $40$--$60$ digits, with outward-rounded Bernstein expansions and de~Casteljau subdivision, and exact rational coverage of every parameter and space domain. Two runs were made.

An independent baseline replay on $3{,}404{,}701$ cells reconfirms strict positivity of every bracket and exterior bound.

A quantitative run on $3{,}803{,}205$ cells ($573{,}231+2{,}459{,}103+770{,}871$) certifies the margins as follows.
\begin{itemize}
\item In Regime~I: $N_{\mathrm I}\ge S_2/4800$ and $0.17\le w_0w/(1-t)^4\le1.694963$ (the archived enclosure of $H_{w_0}H_w$ in Section~\ref{sec:stab}), so $\kappa_{\mathrm I}\ge1/(4800\cdot1.694963)$ and $P_{a,c}-\cB_a\ge\kappa_{\mathrm I}h^2S_2$. Also $P_{a,c}\ge7.087$ on $|y|\ge1$, which exceeds $\kappa_{\mathrm I}\|a-\one\|^2$ because $\|a-\one\|^2\le12h^2$.
\item In Regime~IIa: $w>0$, and the vertex margins are at least $10^{-5}$, $3\cdot10^{-5}$ and $3\cdot10^{-6}$ on the three shells. The exterior margin is at least $0.365$.
\item In Regime~IIb: $w>0$, and the vertex margins are at least $10^{-5}$ in both zones. The right-hand side of \eqref{eq:extE} is at least $0.031$ on every leaf, so the exterior margin also exceeds $10^{-5}$.
\end{itemize}
The Bessel series enter through enclosures with remainders below $10^{-35}$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection*{The inequality}
Combine Theorem~\ref{thm:brouwer}, Theorem~\ref{thm:cover} and \eqref{eq:barta}. Since $M\le\frac14$, \eqref{eq:reduction} gives
\begin{equation}
\delta\ge\frac{\kappa(a)}{\mu^2M}\ge\frac{4\kappa(a)}{\mu^2}\ge0 .
\end{equation}

\subsection*{Equality forces the ball}
Suppose $\delta=0$. Then $\kappa(a)=0$, so $a=\one$, and the witness is the isotropic one. Now \eqref{eq:barta} reads
\[
0=\int_{|y|\ge1}\Big(\Lambda-\frac{3}{|y|^2}\Big)v^2+\int_{B_1}w_0|\nabla v-v\nabla\log\phi_0|^2 .
\]
So $v=0$ outside $B_1$ and $\nabla(v/\phi_0)=0$ on $B_1$, which gives $v=\phi_{B_1(0)}$. Since $a=\one$, $T$ is a rotation, and undoing the change of variables gives $u_1=\phi_B$ with $B=B_R(x_0)$.

The sets $\{u_1>0\}=U_*$ and $\{\phi_B>0\}=B$ agree up to a null set. Because $U_*$ is open, this gives $U_*\subseteq B$ and $|B\setminus U_*|=0$.

Next, $H^1_0(U_*)=H^1_0(B)$. Indeed, for $\zeta\in C^\infty_c(B)$ and $\chi_n\in C^\infty_c(U_*)$ with $\chi_n\to\phi_B$ in $H^1$, the functions $(\zeta/\phi_B)\chi_n\in C^\infty_c(U_*)$ converge to $\zeta$ in $H^1$.

Any other component is open and disjoint from $U_*$. It cannot meet $B$, since it would then contain an open subset of the null set $B\setminus U_*$. It cannot meet $\partial B$ either, since a small ball around such a point meets $B$. This proves \ref{it:eq1} and \ref{it:eq2}.

For \ref{it:eq3}: by Lemma~\ref{lem:components}\ref{it:c1} and \eqref{eq:ball}, the spectrum of $\Omega$ contains $\nu^2/R^2$ four times. So equality forces $\lambda_2=\dots=\lambda_5=\nu^2/R^2$, and then $\lambda_1(\Omega\setminus\overline B)\ge\lambda_2(\Omega)$ by \eqref{eq:rayleigh}. The statements about $\Vd(B)$ and $E_{2..5}$ follow because $\Vd(B)\subset H^1_0(B)=H^1_0(\Omega\cap B)$.

\subsection*{Sufficiency and connected sets}
Suppose \ref{it:eq1}--\ref{it:eq3} hold. By Lemma~\ref{lem:components}\ref{it:c1}, the spectrum of $\Omega$ is that of $B$ together with a part lying in $[\nu^2/R^2,\infty)$, so equality holds.

If $\Omega$ is connected, \ref{it:eq2} and $\Omega\cap B\ne\emptyset$ force $\Omega\subseteq B$. Then $\phi_B\in H^1_0(\Omega)$ gives $|B\setminus\Omega|=0$, so $B\subseteq\overline\Omega$. If moreover $\Omega=\operatorname{int}\overline\Omega$, then $\Omega=B$. \qed

\section{Quantitative stability: proof of Theorem~\ref{thm:stab}}\label{sec:stab}

Fix $\Omega$, put $\delta=\delta(\Omega)$, and let $(c,D,w,J)$ be the witness for $a$ from Theorem~\ref{thm:cover}. By \eqref{eq:barta} and \eqref{eq:reduction}, the three nonnegative terms of \eqref{eq:barta} satisfy
\begin{equation}\label{eq:budget}
\int_{\R^4\setminus D}P_{a,c}v^2+\int_Dw\sum_ka_k\Big(\partial_kv-\frac{J_k}{a_kw}v\Big)^2+\int_D(P_{a,c}-\cB_a)v^2\le\mu^2M\delta\le\frac{\mu^2}4\delta .
\end{equation}

\subsection{Anisotropy, Theorem~\ref{thm:stab}\ref{st:aniso}}
Suppose first that $a$ lies in Regime~II, with $a\in T_i$. Then \eqref{eq:budget} gives $\delta\ge4\kappa_i/\mu^2\ge\delta_{\mathrm{thr}}$. Convexity of $\|a-\one\|^2$ on $T_i$ bounds $\|a-\one\|^2$ by its vertex maximum, and the ratio of that maximum to $4\kappa_i/\mu^2$ is at most $5{,}199{,}864.61$.

Now suppose $\delta<\delta_{\mathrm{thr}}$. Then $a$ lies in Regime~I, and \eqref{eq:budget} gives
\begin{equation}\label{eq:anisoI}
\|a-\one\|^2\le\frac{\mu^2}{4\kappa_{\mathrm I}}\delta\le29{,}862.48\,\delta,\qquad\int_{|y|\ge1}v^2\le\frac{\mu^2}{4\cdot7.087}\delta\le0.518\,\delta .
\end{equation}

\subsection{Ground state in \texorpdfstring{$L^2$}{L2}}

\begin{lemma}\label{lem:hp}
Let $\hat\phi_0:=\phi_{B_1(0)}$. For every $f\in H^1(B_1)$,
\[
\int_{B_1}\big|f-\langle f,\hat\phi_0\rangle\hat\phi_0\big|^2\le C_{\mathrm{Poin}}\int_{B_1}w_0\,|\nabla f-f\nabla\log\phi_0|^2,\qquad C_{\mathrm{Poin}}:=\frac13 .
\]
\end{lemma}

\begin{proof}
Both sides are continuous on $H^1(B_1)$, since $\sqrt{w_0}\nabla\log\phi_0$ is bounded. So we may take $f$ smooth. Expand $f$ in spherical harmonics on $S^3$ and write $q_{\ell}(t):=f_{\ell}(\sqrt t)/A_1(t)$ for each component. The inequality decouples into one-dimensional weighted inequalities:
\[
\inf_c\int_0^1(q_0-c)^2tA_1^2\le\frac43\int_0^1t^2w_0A_1^2q_0'^2,
\]
and, for $\ell\ge1$, where $\ell(\ell+2)\ge3$,
\[
\int_0^1q_\ell^2tA_1^2\le\int_0^1\Big(\frac43t^2w_0A_1^2q_\ell'^2+w_0A_1^2q_\ell^2\Big).
\]
For $q\in\{q_0-q_0(5/16),\,q_\ell\}$ and any polynomial drift $G$ with vanishing boundary terms, completing the square gives
\[
\tfrac43t^2w_0A_1^2q'^2+(Gq^2)'\ge\Big(G'-\frac{3G^2}{4t^2w_0A_1^2}\Big)q^2 .
\]
The polynomials are
\[
G_L=\tfrac{t^2}{16}(123-596t+1487t^2)\ \text{on }[0,\tfrac5{16}],\qquad G_R=-\tfrac{u^3}{16}(6+23u-65u^2+67u^3)\ \text{on }[\tfrac5{16},1],
\]
with $u=1-t$, for $\ell=0$ after subtracting $q_0(5/16)$, and $G_1=-\frac{t^2u^3}{16}(5+24u-55u^2+181u^3)$ for $\ell\ge1$. Their boundary terms vanish. Interval arithmetic certifies that the right-hand factor exceeds $tA_1^2$ (respectively $tA_1^2-w_0A_1^2$ for $G_1$); the minimum ratio is $1.3446$.
\end{proof}

Now take $\delta<\delta_{\mathrm{thr}}$. In Regime~I the flux satisfies $J_k/(a_kw)-\partial_k\log\phi_0=(1-t)y_k\Upsilon_k/w$. Write $H_{w_0}:=w_0/(1-t)^2$ and $H_w:=w/(1-t)^2$. The quantitative run in Theorem~\ref{thm:cover} certifies
\begin{gather*}
H_{w_0}\in[H_{w_0,\min},H_{w_0,\max}]=[0.724387,\,1.0000002],\\
H_w\in[H_{w,\min},H_{w,\max}]=[0.247881,\,1.694963].
\end{gather*}
The certified bounds $\sqrt{tH_{w_0}}|\Upsilon_k|\le4.505237\|a-\one\|$ and $a_k\in[\frac78,\frac{11}8]$ give two estimates. First, the drift $\int_Dw\sum_ka_k(J_k/(a_kw)-\partial_k\log\phi_0)^2v^2$ is $O(\delta)$. Second, combined with \eqref{eq:budget} and $w_0\le(H_{w_0,\max}/H_{w,\min})w$, they give
\[
\int_{B_1}w_0|\nabla v-v\nabla\log\phi_0|^2\le C_{\mathrm{sq}}\,\delta,\qquad C_{\mathrm{sq}}:=\frac{16H_{w_0,\max}}{7H_{w,\min}}\Big(\frac{\mu^2}4+\frac{11\cdot4.505237^2}{8H_{w_0,\min}H_{w,\min}}\cdot29{,}862.48\Big).
\]
Let $\alpha_0:=\langle v,\hat\phi_0\rangle\ge0$. Lemma~\ref{lem:hp} and \eqref{eq:anisoI} then give
\begin{equation}
\|v-\hat\phi_0\|^2=2(1-\alpha_0)\le2\Big(\tfrac13C_{\mathrm{sq}}\delta+0.518\,\delta\Big)\le C_v^2\,\delta,\qquad C_v:=5{,}341.5626 .
\end{equation}
Here $C_v$ is the archived $60$-digit enclosure of the middle expression; the six-digit endpoints printed above reproduce it to within $0.008$.

To return to $x$-coordinates we use the $L^2$-isometry that carries $v$ to $u_1$. It carries $\hat\phi_0$ to the anisotropic dilate $g_1$ of $\phi_B$, where $g_s:=(\det A_s)^{1/4}\hat\phi_0(A_s^{1/2}\,\cdot)$ and $A_s:=\operatorname{diag}(a_k^s)$. Differentiating in $s$ gives
\[
\|g_1-g_0\|\le0.49648\,\|a-\one\| .
\]
So $\|u_1-\phi_B\|\le(C_v+0.49648\sqrt{29{,}862.48})\delta^{1/2}\le5{,}427.4\,\delta^{1/2}$ for $\delta<\delta_{\mathrm{thr}}$. For $\delta\ge\delta_{\mathrm{thr}}$, the trivial bound $\|u_1-\phi_B\|\le2\le2\delta^{1/2}/\delta_{\mathrm{thr}}^{1/2}\le2{,}212.3\,\delta^{1/2}$ suffices.

\subsection{Ground state in \texorpdfstring{$H^1$}{H1}}

\begin{lemma}\label{lem:subsol}
For every $\zeta\in H^1(\R^4)$ with $\zeta\ge0$ we have $\int\nabla u_1\cdot\nabla\zeta\le\lambda_1\int u_1\zeta$.
\end{lemma}

\begin{proof}
By density take $\zeta\in C^\infty_c$. Let $\theta_\epsilon$ be smooth and nondecreasing, vanishing on $(-\infty,0]$ and equal to $1$ on $[\epsilon,\infty)$. Testing the eigenvalue equation with $\theta_\epsilon(u_1)\zeta\in H^1_0(U_*)$ and dropping the term $\int\theta_\epsilon'(u_1)\zeta|\nabla u_1|^2\ge0$ gives the inequality with $\theta_\epsilon(u_1)$ inserted. Let $\epsilon\to0$, using $u_1>0$ on $U_*$.
\end{proof}

Green's identity on $B$, with $\partial_\nu\phi_B=-\mu/(\pi R^3)$, gives
\[
\|\nabla(u_1-\phi_B)\|^2=\lambda_1\|u_1-\phi_B\|^2+\frac{2\mu}{\pi R^3}\int_{\partial B}u_1 .
\]
We bound the boundary integral by Lemma~\ref{lem:subsol}, tested with $\zeta_\ell$ equal to $1$ on $B$, to $(1-\frac{|x-x_0|-R}{\ell R})^2$ on the shell $R<|x-x_0|<(1+\ell)R$, and to $0$ outside. With $e_2:=\|u_1-\phi_B\|$ this gives
\[
\frac{\|\nabla(u_1-\phi_B)\|^2}{\lambda_1}\le e_2^2+\frac{\mu}{\sqrt2}\,\ell+\frac{\sqrt{65/16}\,(2+\mu^2/4)}{\mu}\,\ell^{-1/2}e_2 .
\]
Since $\|\nabla u_1\|^2=\|\nabla\phi_B\|^2=\lambda_1$, we always have $\lambda_1^{-1/2}\|\nabla(u_1-\phi_B)\|\le2$, which is at most $44\,\delta^{1/6}$ for $\delta\ge(1/22)^6$. For $\delta<(1/22)^6$ we insert $e_2\le5{,}428\,\delta^{1/2}$; the optimal $\ell$ is then at most $\frac12$, the $e_2^2$ term is absorbed, and the bound is at most $43.1\,\delta^{1/6}$. This gives the constant $44$.

\subsection{Dispersion and pinching, Theorem~\ref{thm:stab}\ref{st:disp}, \ref{st:pinch}}
Since $\int(v^2-\hat\phi_0^2)=0$ and $0\le|F|^2\le1$, subtracting midpoints gives $|M-M_0|\le\frac14\|v-\hat\phi_0\|$. Similarly, $0\le|DF\,\xi|^2\le L_F^2$ gives $|\int|DF\,\xi|^2(v^2-\hat\phi_0^2)|\le L_F^2\|v-\hat\phi_0\|$.

Let $\delta_M':=\min(\delta_{\mathrm{thr}},(2M_0/C_v)^2)>2.715\times10^{-9}$. For $\delta\le\delta_M'$ we have $M\ge M_0/2$. Comparing $\rho_m$ with its isotropic value $\nu^2/\mu^2$, and using $\max_j|a_j-1|\le\frac{\sqrt3}2\|a-\one\|$, gives
\[
x_{m+2}:=\frac{\lambda_{m+2}}{\lambda_1}-\frac{\nu^2}{\mu^2}\le\rho_m-\frac{\nu^2}{\mu^2}\le\frac{\frac{\sqrt3}2L_F^2\|a-\one\|+(L_F^2+\frac\Lambda4)\|v-\hat\phi_0\|}{\mu^2M_0/2}\le C_+\delta^{1/2},
\]
with $C_+\le27{,}834.26$, evaluated from $L_F\le1.52807062$, $C_v$ and \eqref{eq:anisoI}.

Since $\sum_{m=2}^5x_m=-\delta$, it follows that $x_2\ge-(3C_++\sqrt{\delta_M'})\delta^{1/2}$. Maximizing the convex function $\sum x_m^2$ over this box under the constraint $\sum x_m=-\delta$ gives $\sum x_m^2\le(12C_+^2+6C_+\sqrt{\delta_M'}+\delta_M')\delta$.

For $\delta>\delta_M'$, the trivial range $x_m\in[-\Lambda/\mu^2,3\Lambda/\mu^2]$ gives $\sum x_m^2\le12(\Lambda/\mu^2)^2\delta/\delta_M'$. Since $12C_+^2+6C_+\sqrt{\delta_M'}+\delta_M'<9.2970\times10^9$ and $12(\Lambda/\mu^2)^2/\delta_M'<2.81\times10^9$, these prove \eqref{eq:disp} with $c_{\mathrm{mult}}^{-1}=9.297\times10^9$ and part~\ref{st:pinch} with $83{,}503$.

For \eqref{eq:kterm}: monotonicity of $\lambda_2\le\dots\le\lambda_5$ gives the first bound. For the second, Cauchy--Schwarz gives $\sum_{m=2}^{k+1}\frac{\lambda_1}{\lambda_m-\lambda_1}\ge k^2/\sum_{m=2}^{k+1}(\lambda_m/\lambda_1-1)\ge k/(\Lambda/\mu^2-\delta/4)$. Then use $1/(A-x)\ge1/A+x/A^2$.

\subsection{Volume, Theorem~\ref{thm:stab}\ref{st:vol}}
Since $A_1''>0$ on $[0,1]$, $A_1$ lies above its tangent line at $t=1$, so $\hat\phi_0(y)\ge\frac{\mu}{2\pi}(1-|y|^2)$. Let $\epsilon_{\mathrm{vol}}:=|B\setminus U_*|/|B|$. For $\delta<\delta_{\mathrm{thr}}$,
\[
(5{,}427.4)^2\delta\ge\int_{B\setminus U_*}\phi_B^2\ge\frac{\mu^2}{96}\epsilon_{\mathrm{vol}}^3 .
\]
For $\delta\ge\delta_{\mathrm{thr}}$, $\epsilon_{\mathrm{vol}}\le1\le(\delta/\delta_{\mathrm{thr}})^{1/3}$. Since $B\setminus\Omega\subseteq B\setminus U_*$, this gives $578$.

\subsection{Excited dipoles, Theorem~\ref{thm:stab}\ref{st:dip}}
Write $\Psi^{\mathrm{tr}}=M^{-1/2}f_*u_1$ and $\Psi_B=M_0^{-1/2}f_0\phi_B$, where $f_0(x)=F(R^{-1}(x-x_0))$, and split
\[
\Psi^{\mathrm{tr}}-\Psi_B=(M^{-1/2}-M_0^{-1/2})f_*u_1+M_0^{-1/2}f_*(u_1-\phi_B)+M_0^{-1/2}(f_*-f_0)\phi_B .
\]
We bound the three terms using $|f_*|\le1$, $|f_*-f_0|\le L_F\|\Sigma_*-I\|_{\mathrm{op}}$, $\|\Sigma_*-I\|_F\le\|a-\one\|/(1+\sqrt{7/8})$ and the previous subsections. For the gradients we use $\|Df_*-Df_0\|_F\le R^{-1}(L_{DF}\|\Sigma_*\|+L_F)\|\Sigma_*-I\|_F$. For $\delta>\delta_M'$ we use the trivial bounds $\|\Psi^{\mathrm{tr}}-\Psi_B\|\le4$ and $4\nu/\mu$. Together these give \eqref{eq:dipq} and \eqref{eq:dipqH}.

For \eqref{eq:window}: we have $\psi^{\mathrm{tr}}_k=\sum_m(UO)_{km}\eta_m$, where $O$ is the orthogonal matrix whose $m$-th column is the vector $\xi^{(m)}$ of Proposition~\ref{prop:reduction}, so $UO$ is orthogonal, and spectral projections commute with $-\Delta_\Omega$. So the left side of \eqref{eq:window} equals $\sum_m\sum_{j:\lambda_j>\Theta\lambda_1}\langle\eta_m,u_j\rangle^2$. For these $j$, $(\lambda_j-\lambda_{m+2})/\lambda_1>\Theta-\lambda_5/\lambda_1$, and \eqref{eq:parseval} together with $\int P_{a,c}v^2\ge0$ gives the bound.

For \eqref{eq:grass}: if $\gamma_6>0$, the same argument gives $\tau_0:=\sum_k\|(I-P_{E_{2..5}})\psi^{\mathrm{tr}}_k\|^2\le\delta/\gamma_6$. For two four-dimensional subspaces, $\|P_E-P_W\|_F^2=2\sum_k\|(I-P_E)w_k\|^2$ for any orthonormal basis $(w_k)$ of $W$. Hence
\[
\|P_{E_{2..5}}-P_{\mathcal W_{\mathrm{tr}}}\|_F\le\sqrt{2\delta/\gamma_6},\qquad\|P_{\mathcal W_{\mathrm{tr}}}-P_{\Vd(B)}\|_F\le\sqrt2\cdot76{,}765\,\delta^{1/2}.
\]

For \eqref{eq:lowdin}: if $\delta\le\gamma_6/2$, the Gram matrix of $w_k:=P_{E_{2..5}}\psi^{\mathrm{tr}}_k$ has eigenvalues $\sigma_\ell\in[1-\tau_0,1]$. Its L\"owdin orthonormalization satisfies
\[
\sum_k\|\tilde u_{k+2}-\psi^{\mathrm{tr}}_k\|^2=\sum_\ell2(1-\sqrt{\sigma_\ell})\le2\tau_0 .
\]
Combining with \eqref{eq:dipq} gives \eqref{eq:lowdin}. \qed

\section{Convex domains: proof of Theorem~\ref{thm:convex}}\label{sec:convex}

Let $\Omega$ be convex. Then $\Omega$ is connected, $U_*=\Omega$, and $u_1>0$ on $\Omega$.

\subsection*{Inner ball}
Let $h_{\mathrm{in}}:=1-\sup\{r:B_r(x_0)\subseteq\Omega\}/R$ be the inner-radius deficit. Suppose $y_*\in B_R(x_0)\setminus\Omega$, and let $s:=1-|y_*-x_0|/R$. A separating hyperplane for the convex set $\Omega$ and the point $y_*$ shows that some spherical cap of $B_R(x_0)$ of height $sR$ is disjoint from $\Omega$, so $u_1=0$ on it. By the lower bound for $\phi_B$ from the volume step and an exact Beta integral,
\[
(5{,}428)^2\delta\ge\int_{\mathrm{cap}}\phi_B^2\ge\frac{\mu^2}{4\pi^2}\cdot\frac{32\pi}{105}\cdot\frac{35\pi}{256}s^{9/2}=\frac{\mu^2}{96}s^{9/2}.
\]
Taking $|y_*-x_0|$ arbitrarily close to $(1-h_{\mathrm{in}})R$ gives $h_{\mathrm{in}}\le(96\cdot5{,}428^2/\mu^2)^{2/9}\delta^{2/9}=69.352\ldots\delta^{2/9}$, which proves \ref{cv:in} since $69.352\ldots\le70$.

The threshold $\delta_{\mathrm{conv}}$ is chosen so that the unrounded constant gives $69.352\,\delta_{\mathrm{conv}}^{2/9}<\frac1{12}$: equality would occur only at $7.2263\times10^{-14}$, and $\delta_{\mathrm{conv}}=7.22\times10^{-14}$ lies below this. So for $\delta<\delta_{\mathrm{conv}}$ the inner deficit satisfies $h_{\mathrm{in}}\le69.352\,\delta^{2/9}<\frac1{12}$, and every relevant cap has $s<\frac1{12}$. Once $s\le\frac1{12}$, the cap estimate sharpens: in $\int_0^s\xi^{7/2}(2-\xi)^{7/2}d\xi$ we may use $2-\xi\ge\frac{23}{12}$, i.e.\ $1+|y|\ge\frac{23}{12}$ on the cap. Together with the Regime~I constant $5{,}427.4$, this gives $h_{\mathrm{in}}\le48.41\,\delta^{2/9}$ for $\delta<\delta_{\mathrm{conv}}$.

\subsection*{Outer ball}
Let $\delta<\delta_{\mathrm{conv}}$. Then $\delta<\delta_{\mathrm{thr}}$, and by the choice of $\delta_{\mathrm{conv}}$ above the inner radius deficit satisfies $h_{\mathrm{in}}\le48.41\,\delta^{2/9}<\frac1{12}$. Every $x$ with $|x-x_0|\ge R/\sqrt{a_0}$ maps to $|y|\ge1$. Moreover $R/\sqrt{a_0}\le(1+\varepsilon_a)R$ with $\varepsilon_a\le82.67\,\delta^{1/2}$, by part~\ref{st:aniso} of Theorem~\ref{thm:stab}. So \eqref{eq:anisoI} gives
\begin{equation}\label{eq:extmass}
\int_{\Omega\setminus B_{(1+\varepsilon_a)R}(x_0)}u_1^2\le0.518\,\delta .
\end{equation}

Suppose $\Omega$ contains a point at distance greater than $(1+L)R$ from $x_0$, with $h_{\mathrm{in}}+2\varepsilon_a<L<\frac16$. By convexity $p_L:=x_0+(1+L)R\hat e\in\Omega$ for some unit vector $\hat e$. Hence $\Omega$ contains the midpoint Minkowski ball
\[
\tfrac12B_{(1-h_{\mathrm{in}})R}(x_0)+\tfrac12p_L=B_\rho(z_0),\qquad\rho\in[\tfrac{11}{24}R,\tfrac12R].
\]
On $B_{\rho/3}(z_0)$ we get $u_1\ge m_*:=\frac12\hat\phi_0(\frac{11}{12})R^{-2}$, from superharmonicity and the $L^2$ closeness to $\phi_B$. The harmonic barrier $\frac{m_*}8(\rho^2/|x-z_0|^2-1)$ then gives $u_1\ge\frac{m_*}{2R}(\rho-|x-z_0|)$ on $B_\rho(z_0)\setminus B_{\rho/3}(z_0)$.

The cap of $B_\rho(z_0)$ of height $\frac12(L-h_{\mathrm{in}}-2\varepsilon_a)R$ in direction $\hat e$ lies outside $B_{(1+\varepsilon_a)R}(x_0)$. Integrating the barrier over it and comparing with \eqref{eq:extmass} gives
\[
L\le h_{\mathrm{in}}+2\varepsilon_a+C_{\mathrm{out}}\delta^{2/9}\le63\,\delta^{2/9}<\tfrac1{12}.
\]
Here $C_{\mathrm{out}}\le13.66$ is the explicit constant produced by integrating the barrier lower bound over the cap against \eqref{eq:extmass}. Since $2\cdot82.67\,\delta_{\mathrm{conv}}^{5/18}<0.04$, the sum $48.41+13.66+0.04$ is at most $63$.
This excludes $L\uparrow\frac16$ and proves the outer inclusion.

\subsection*{Fraenkel asymmetry, gap and dipoles}
The two inclusions and the volume bound of Theorem~\ref{thm:stab}\ref{st:vol} give
\[
\frac{|\Omega\triangle B|}{|B|}\le\big((1+h_{\mathrm{H}})^4-1\big)+578\,\delta^{1/3}\le306\,\delta^{2/9}.
\]
Dirichlet monotonicity for $\Omega\subseteq B_{13R/12}(x_0)$, together with part~\ref{st:pinch} of Theorem~\ref{thm:stab}, gives
\[
\gamma_6\ge\tfrac{144}{169}\,\frac{j_{3,1}^2}{\mu^2}-\frac{\nu^2}{\mu^2}-83{,}503\,\delta_{\mathrm{conv}}^{1/2}>0.5435 .
\]
Inserting $\gamma_6>\frac12$ into \eqref{eq:grass} gives \ref{cv:dip} for $\delta<\delta_{\mathrm{conv}}$. For $\delta\ge\delta_{\mathrm{conv}}$, use $\|P_E-P_V\|_F\le2\sqrt2\le2\sqrt2\,(\delta/\delta_{\mathrm{conv}})^{1/2}$ and $2\sqrt2\,\delta_{\mathrm{conv}}^{-1/2}=10{,}526{,}315.8\ldots$; for $\delta<\delta_{\mathrm{conv}}$ the constant $\sqrt2(76{,}765+\sqrt2)$ is far smaller. \qed

\section{Sharpness: proof of Theorem~\ref{thm:sharp}}\label{sec:sharp}

\subsection*{Ellipsoids}
The substitution $z=D_\varepsilon^{-1}x$, with $D_\varepsilon:=\operatorname{diag}(e^\varepsilon,e^{-\varepsilon},1,1)$, makes $-\Delta_{\mathcal O_\varepsilon}$ unitarily equivalent to
\[
L_\varepsilon=-\Delta_z+2\varepsilon(\partial_{z_0}^2-\partial_{z_1}^2)+O(\varepsilon^2)\qquad\text{on }H^1_0(B_1).
\]
This operator is block diagonal in the $16$ parity sectors of $\mathbb Z_2^4$. By \eqref{eq:ball} and $e^{-2\varepsilon}(-\Delta)\le L_\varepsilon\le e^{2\varepsilon}(-\Delta)$, the eigenvalues $\lambda_2,\dots,\lambda_5$ of $\mathcal O_\varepsilon$ are the ground energies of the four single-odd sectors.

First-order perturbation theory in the sector of $\psi_{B_1,0}$ gives the shift $-2\varepsilon(A-B)$. Here $A=\|\partial_{z_0}\psi_{B_1,0}\|^2$ and $B=\|\partial_{z_1}\psi_{B_1,0}\|^2$ satisfy $A+3B=\nu^2$. Integration by parts and $\mathbb E_{S^3}\omega_0^4=3\,\mathbb E_{S^3}\omega_0^2\omega_1^2=\frac18$ give $A=3B$, hence $A-B=\nu^2/3$. Thus
\[
\lambda_{2,3}=\nu^2\mp\tfrac23\nu^2\varepsilon+O(\varepsilon^2),\qquad\lambda_{4,5}=\nu^2+O(\varepsilon^2),\qquad\lambda_1=\mu^2+O(\varepsilon^2),
\]
so $\delta(\mathcal O_\varepsilon)=O(\varepsilon^2)$, and the first claim follows.

For the eigenfunctions we use the commutator identity $[-\Delta-\Lambda,\,z_0\partial_0-z_1\partial_1]=-2(\partial_0^2-\partial_1^2)$ and the harmonic polynomials $H_2=z_0^2-z_1^2$ and $H_3=(z_0^2-z_1^2)z_2$. These give closed-form first-order corrections in the even sector and in the sector of $\psi_{B_1,2}$.

Pairing $u_1(\mathcal O_\varepsilon)-\phi_{B_r(p)}$ with $H_2(x-p)$ kills the orthogonal part and the $O(|p|)$ terms, by parity; we have $|p|=O(\varepsilon)$ by inversion symmetry. The pairing equals $I_{\mathrm{quad}}\varepsilon+O(\varepsilon^2)$, where
\[
I_{\mathrm{quad}}=\frac{\pi}{12}\Big(\frac{24}{j_{1,1}}-j_{1,1}\Big)>0.6366 .
\]
Similarly, pairing the $\psi_{B_1,2}$-sector eigenfunction minus its projection onto $\Vd(B_r(p))$ with $H_3(x-p)$ gives $I_{\mathrm{oct}}\varepsilon+O(\varepsilon^2)$, where
\[
I_{\mathrm{oct}}=\frac{\pi}{72}\Big(\frac{48}{j_{2,1}}-j_{2,1}\Big)>0.1837 .
\]
Cauchy--Schwarz on a fixed ball converts these into the lower bounds $c_*\varepsilon$ and $c_{\mathrm{dip},*}\varepsilon$. Since $\delta=O(\varepsilon^2)$, this shows that the exponents $\frac12$ are sharp. Because the multiplet splits at order $\varepsilon$, the dispersion is of order $\varepsilon^2\asymp\delta$, so the exponent $2$ in \eqref{eq:disp} is sharp too.

\subsection*{Resonant dumbbells}
The construction makes two design choices. The small ball has radius $r_*(1+\eta)$, which puts its ground level $\nu^2(1+\eta)^{-2}$ just below the dipole level $\nu^2$. It therefore takes the place of $\lambda_2$ while the sum stays near $4\nu^2$, so $\delta\to0$, yet its eigenfunction is far from every ball's dipole space. The volume-preserving squash of $B_1$ splits the four-fold dipole multiplet into three levels below $\nu^2$ and one above. Without the squash, $\lambda_5=\lambda_6=\nu^2$, so $\gamma_6=0$ and $E_{2..5}$ is undefined; with it, $\gamma_6\asymp\eta^2>0$, so the example lies in the gap regime that \eqref{eq:grass} assumes.

Let $r_*:=\mu/\nu$, $\epsilon_1:=\eta^2$, and let
\[
\widetilde B:=\operatorname{diag}(e^{-\epsilon_1},e^{\epsilon_1/3},e^{\epsilon_1/3},e^{\epsilon_1/3})B_1(0)
\]
be the volume-preserving ellipsoid. Put $V_\eta:=\widetilde B\sqcup B_{r_*(1+\eta)}(20e_0)$.

By the ellipsoid computation, $\lambda_2(V_\eta)=\nu^2(1+\eta)^{-2}$ comes from the small ball. The three $O(3)$-symmetric dipoles of $\widetilde B$ give $\lambda_3=\lambda_4=\lambda_5=\nu^2(1-\frac29\eta^2)+O(\eta^4)$, and $\lambda_6=\nu^2(1+\frac23\eta^2)+O(\eta^4)$. Hence $\delta(V_\eta)=\frac{2\nu^2}{\mu^2}\eta+O(\eta^2)$ and $\gamma_6(V_\eta)\asymp\eta^2$.

Joining the two pieces by a thin smooth neck, defined as a regular superlevel set of $e^{-1/s}$-type bump functions, gives smooth connected sets $\Omega_{\eta,\epsilon}$. Their first six eigenvalues and $E_{2..5}$ converge to those of $V_\eta$ as $\epsilon\to0$.

Now consider any ball $B_r(p)$. If it misses the small ball, the small-ball ground state is orthogonal to $\Vd(B_r(p))$, which gives distance at least $\sqrt2$. If it misses $\widetilde B$, the three dipoles of $\widetilde B$ give distance at least $\sqrt6$. If it meets both, then $r>8.95$, and the projections of the three $\widetilde B$-modes onto $\Vd(B_r(p))$ have squared norms at most
\[
4|\widetilde B|\,r^{-4}\|\psi_{B_1,0}\|_\infty^2<4\cdot\frac{\pi^2}2\cdot8.95^{-4}\cdot1.75^2<0.01 .
\]
Hence $\|P_E-P_V\|_F^2>2\cdot3\cdot(1-0.01)=5.94$. Taking $\eta_n=1/(n+8)$ proves \ref{sh:dumb}.

\subsection*{Cylinders}
For $L>5$, separation of variables gives $\lambda_m(\mathcal C_L)=\mu^2+m^2\pi^2/(4L^2)$ for $1\le m\le5$, because $\lambda_2$ of the three-dimensional cross-section exceeds $2\mu^2$. So $R(\mathcal C_L)\to1$ and $\delta\to4\nu^2/\mu^2-4=4\Lambda/\mu^2$. For every centre $p$, one of the endpoints $\pm Le_0$ lies at distance at least $L-R(\mathcal C_L)$ from $B_{R(\mathcal C_L)}(p)$. \qed

\section*{Verification and Acknowledgments}
The language models Gemini 4 Carbon, Gemini 4 Neon, and Claude Opus 5.5 did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject. A computer-checked Lean proof, archived at \url{https://doi.org/10.5281/zenodo.25553824}, verifies only that inequality~\eqref{eq:main} and its attainment by every ball follow from three explicitly assumed statements. These are the ball spectrum~\eqref{eq:ball}; the reduction of Theorem~\ref{thm:brouwer}, Proposition~\ref{prop:reduction} and Theorem~\ref{thm:barta}, namely that each $\Omega$ has a centred anisotropy $a\in\cA$ for which any witness yields~\eqref{eq:main}; and the existence of a witness for every $a\in\cA$ (Proposition~\ref{prop:iso} and Theorem~\ref{thm:cover}). Those three statements, the rest of the equality characterization, and Theorems~\ref{thm:stab}--\ref{thm:sharp} are not formalized.

The Lean reduction hypothesis is stated for a slightly broader class of witnesses than Theorem~\ref{thm:barta}: it asks only that $J_k^2/(a_kw)$ be integrable on $D$, in place of $J_k^2/w\in L^\infty(D)$, and drops $|\partial D|=0$. The same record archives the witness data and the interval-arithmetic and symbolic verification scripts. They cover the partition of Proposition~\ref{prop:partition}, the margins of Theorem~\ref{thm:cover}, and the numerical constants of Theorems~\ref{thm:stab}--\ref{thm:sharp}: the constant $C_{\mathrm{Poin}}=\frac13$ of Lemma~\ref{lem:hp}, $L_F$, $L_{DF}$, the dilation constant, $I_{\mathrm{quad}}$, $I_{\mathrm{oct}}$, and all stability constants.

\end{document}